\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Vocabulary order and statistical information},
pdfsubject={Minimax categorical learning from inverse transform samples}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}

\newcommand{\Pc}{\mathcal P}
\newcommand{\Dkl}{D_{\mathrm{KL}}}
\newcommand{\TVd}{d_{\mathrm{TV}}}
\newcommand{\rr}{\mathcal R}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\argmax}{\operatorname*{arg\,max}}

\newcommand{\trc}{\operatorname{tr}}

\newcommand{\cat}{\operatorname{Cat}}

\newcommand{\fitp}{\widehat p}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ol}{\overline}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Vocabulary order and statistical information\par}
\vspace{.45em}
{\large Learning probabilities from independent tokens and their sampling uniforms\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
The order of categories in inverse transform sampling has no effect on the distribution of the returned token. It can have a first-order effect on what one can learn if the uniform draw is recorded. Suppose every mass is between two constant multiples of $1/k$, with $k$ categories. For $n\ge Ck$, we obtain minimax expected forward KL of order $k/n^2$ by changing the order across independent draws. The corresponding rate with one order is $k^2/n^2$, even with exact uniforms. Revealing every perturbation of a Gumbel-max sampler also gives $k^2/n^2$. With at most $L$ reusable circular orders the optimal rate is $k^2/(n^2\min\{L,k\})$, even allowing free rotations and reversals. Local permutations suffice, and $\lceil\log_2 n\rceil$ visible bits per uniform suffice. A lower bound covers every preassigned order design. Below a constant multiple of the dimension there is a distinct obstruction from the number of halfspaces per response. For a linear conditional teacher, the improvement persists with one response per independent continuous input. A one-pass projection method attains the fast rate after a logarithmic increase in the sample threshold. We compare it with batch fits and direct messages. We also characterize the consistency threshold for preassigned orders and test a nonuniform grouping rule on 384 text states. The identified gain concerns the information in a constrained sample, and does not extend to unrestricted communication.
\end{abstract}
\section{One token, two moving boundaries}
A categorical simulator maps a point in $[0,1]$ to a token by finding which interval contains the point. If the point is retained, each token gives two inequalities for cumulative probabilities. In a fixed order, moving mass between neighbors changes just one boundary. Vary the order and the same movement can change many boundaries.

Consider four probabilities all equal to $1/4$. Transfer $\delta<1/4$ from token 2 to token 1. In order $(1,2,3,4)$ the old and new sampling rules disagree on a set of uniforms of length $\delta$. In order $(1,3,4,2)$ this length is $3\delta$. Neither experiment changes a token marginal at any given probability vector. Both are ordinary independent samples when one discards the uniforms. What changes is the distance between candidate models as measured by replaying the same randomness.

Randomly permuted inverse transform sampling is an existing construction in language-model watermarking \cite{kuditipudi,li}. Pairing an observed token with its sampling noise also has direct precedents in generation and distillation \cite{ptp,kforce,gd}. We ask how accurately the underlying distribution itself can be learned, which design minimizes the worst-case loss, and how much can be gained from a single response at each new input.

\subsection{Three observation rules}
Fix constants $0<a<1<A<\infty$, an integer $k\ge2$ and
\[
       \Pc_k=\{p\in\mathbb R^k:\ \sum_i p_i=1,\quad a/k\le p_i\le A/k\}.
\]
For a permutation $\pi$ listing the categories, let $F_j^\pi(p)=\sum_{i=1}^j p_{\pi_i}$ and $F_0^\pi=0$. A draw uses an independent uniform $U\in[0,1)$, finds $j$ with $F_{j-1}^\pi(p)\le U<F_j^\pi(p)$ and returns $Y=\pi_j$. The designer chooses a list of orders independently of the parameter and the uniforms. The list is known to the learner. It may be random with dependent entries. A fixed order is one repeated permutation. A changing order may be freshly sampled at each observation or set by a deterministic schedule. Every label file, conditional on the list, has exactly the law $\cat(p)^{\otimes n}$.

In the visible experiment the learner gets each $U$ or the index of a known cell containing $U$. A prefix of $b$ bits specifies the cell $[\lfloor 2^b U\rfloor/2^b,(\lfloor 2^b U\rfloor+1)/2^b)$. The service uses private independent jitter inside each cell. In a second experiment independent standard Gumbels $G_i$ give $Y=\argmax_i(\log p_i+G_i)$, and the full perturbation vector is observed for each draw. In the ordinary experiment only the labels and design are observed. Randomness for the observations is independent of the target. All laws are ideal real-arithmetic laws.

For a specified experiment the risk is
\[
           \rr=\inf_{\fitp}\sup_{p\in\Pc_k}\E_p\Dkl(p\|\fitp).
\]
We use natural logarithms. Estimates may be arbitrary distributions. For lower bounds under a prior supported on the envelope, the optimal estimator is the posterior mean and belongs to the envelope. This follows by expanding the conditional forward divergence. For $p,q$ both in the envelope, Taylor expansion with the normalization constraint gives
\begin{equation}\label{eq:metric}
   \frac{k}{2A}\norm{p-q}_2^2\le\Dkl(p\|q)\le \frac{k}{a}\norm{p-q}_2^2 .
\end{equation}
All unspecified comparison constants can depend on $a,A$ only.

\begin{theorem}[Order of the vocabulary]\label{th:order}
There is a constant $C$ such that for $n\ge Ck$ the following orders hold.
\begin{center}
\begin{tabular}{lr}
\toprule
Observed sample & Minimax expected KL\\
\midrule
Labels without associated randomness & $\asymp k/n$\\
Gumbel-max with all Gumbels & $\asymp k^2/n^2$\\
Inverse transform with one fixed order and exact uniforms & $\asymp k^2/n^2$\\
Inverse transform with fresh independent uniform orders & $\asymp k/n^2$\\
Best deterministic order schedule & $\asymp k/n^2$\\
\bottomrule
\end{tabular}
\end{center}
Both faster rates hold with either exact uniforms or cells of width at most $1/n$. No preassigned list of orders can improve the last rate even with exact uniforms.
\end{theorem}
The order can thus buy a factor $k$ over two natural ways of revealing the entire sampling randomness. For $n$ a sufficiently large fixed multiple of $k$, this changes a constant-order loss to a vanishing loss. The proof does not imply that the crossover occurs at $n=k$.
\begin{theorem}[Two further obstructions]\label{th:obs}
For every inverse transform design with exact uniforms,
\[
             \rr\ge c\left(1-\frac{2n+1}{k}\right)_+^2 .
\]
If the learner sees all labels but at most $B$ additional bits about randomness beyond an independent order design, then, for $n\ge k$,
\[
             \rr\ge c\,\frac{k}{n}\,2^{-2B/(k-1)} .
\]
Here the order design alone carries no information about observations or target before the labels are drawn. The bit bound also applies to other sampling rules with the ordinary product label law conditional on the public design.
\end{theorem}
For $n$ a sufficiently large constant multiple of $k$, the fast rate requires $\frac12(k-1)\log_2 n-O(k)$ bits and is attainable with $n\lceil\log_2 n\rceil$. At that scale these have the same order. We leave the optimal bit count for $n/k\to\infty$ and the precise crossover in $n/k$ unresolved. A public deterministic list is part of the design. Its description, if needed by a deployment, has a cost separate from bits carrying information about the realized uniforms.

\smallhead{Reusing orders.}
Section~\ref{sec:bank} prices a finite list of orders. The converse counts how many regions of a probability cube the comparisons can separate. For the upper bound one can estimate local probabilities despite not knowing where a block begins in the cumulative distribution.

\smallhead{Conditional prediction.}
Section~\ref{sec:conditional} gives a second separation with continuous features. With $d$ features and one label at each input, a linear probability class has loss of order $kd^2/n^2$ under changing orders. A fixed order costs $k^2d^2/n^2$ in a common large-sample regime. Even a simple teacher with no repeated inputs can benefit.

\section{From cumulative shifts to prediction error}\label{sec:shift}
Let $d_\pi(p,q)$ be the probability that the two models output different labels for the same uniform and order. Write $z=q-p$ and $s_j=\sum_{i\le j}z_{\pi_i}$. The event of a disagreement is the union of the intervals between corresponding boundaries. If one comparison changes, the token rank is different. Conversely a rank change alters at least one comparison. In particular
\begin{equation}\label{eq:disjoint}
 \sum_{j=1}^{k-1}\min\{a/(2k),|s_j|\}\le d_\pi(p,q)\le
      1\wedge\sum_{j=1}^{k-1}|s_j| .
\end{equation}
For the lower bound retain only the portion within $a/(2k)$ of the old boundary. These portions are disjoint up to endpoints. Counting whole intervals in this direction could double count.

\begin{lemma}[Random prefixes]\label{lem:prefix}
For a uniform order $\pi$,
\[
        \E_\pi d_\pi(p,q)\asymp\min\{1,k\norm{p-q}_2\}.
\]
For $n\ge Ck$ there exists a deterministic list with the same lower bound for $n^{-1}\sum_i d_{\pi_i}(p,q)$ simultaneously for all $p,q\in\Pc_k$.
\end{lemma}
\begin{proof}
A prefix with length uniform on $\{0,\ldots,k\}$ of a uniform order has a useful representation. Draw $T$ uniform on $[0,1]$, then include each coordinate independently with probability $T$. A specified $j$-set has probability
$\int_0^1 t^j(1-t)^{k-j}dt=1/[(k+1)\binom{k}{j}]$.
Its sum against a zero-sum unit vector $x$ equals $W=\sum_l x_l(I_l-T)$. Conditional on $T\in[1/4,3/4]$ and its value, $\E W^2=T(1-T)\ge3/16$ and $\E W^4\le4$ by independence and expansion. Paley--Zygmund applied to $W^2$ gives $\Pp(|W|\ge c)\ge c'$ for absolute positive constants after averaging $T$. Also $\E|W|\le1$. Taking $x=z/\norm z_2$ in \eqref{eq:disjoint} proves the random-order claim, with zero displacement trivial.

For a deterministic list consider
\[
 g_\pi(x)=\frac1{k+1}\sum_{j=0}^k\min(1,|\langle v_{\pi,j},x\rangle|),
\]
where $v_{\pi,j}$ indicates the first $j$ indices. We just proved $\E_\pi g_\pi(x)\ge c''$ uniformly over the zero-sum unit sphere. For an iid list the expected supremum of the absolute difference between empirical and population averages is at most $C\sqrt{k/n}$. To see this, introduce an independent copy of the list, apply Jensen, interchange each pair with probability one half and use the triangle inequality. This bounds the deviation by twice
$\E\sup_x|n^{-1}\sum_i\epsilon_i g_{\pi_i}(x)|$
for independent fair signs $\epsilon_i$. Move a uniform random rank $J_i$ from each average outside the supremum by Jensen. The contraction inequality for Rademacher sums applied to the one-Lipschitz function $v\mapsto\min(1,|v|)$, zero at zero, bounds the last expectation by
\[
        \frac{2}{n}\E\norm{\sum_i\epsilon_i v_{\pi_i,J_i}}_2
           \le 2\sqrt{k/n}.
\]
Taking $n\ge Ck$ ensures existence of a list with all empirical averages at least $c''/2$. Use $\min(u,vw)\ge\min(u,v)\min(1,w)$ for nonnegative arguments in \eqref{eq:disjoint}. This proves the simultaneous lower bound. It does not give a certificate for a particular finite list.
\end{proof}

\subsection{A stable convex fit}
Given a token at rank $j$ and cell $[l,u]$ containing its uniform, impose
\begin{equation}\label{eq:slabs}
          F_{j-1}^{\pi}(q)\le u,\qquad F_j^\pi(q)\ge l.
\end{equation}
Take $l=u=U$ for exact observation. Minimize squared Euclidean norm on the envelope intersected with every observed pair of halfspaces. Feasibility follows from the teacher, and strict convexity gives uniqueness. A fresh exact disagreement can fail to violate the two inequalities only when the actual uniform is within one cell width $\Delta$ of a boundary of $q$. For a fresh draw in design position $i$, let $V_i(q)$ denote violation probability and $d_i(p,q)$ disagreement. Then
\begin{equation}\label{eq:precision}
                  d_i(p,q)\le V_i(q)+2k\Delta .
\end{equation}
For random orders take both probabilities over a new order too.

We record a version of a standard support-constraint argument \cite{campi,stable,helly} allowing independent, nonidentically distributed blocks. Each block below contains all halfspaces from one observation.
\begin{lemma}[Validation after random deletion]\label{lem:stable}
Let independent blocks impose linear constraints in $m$ real dimensions, with deterministic polyhedral restrictions and a strictly convex differentiable objective having a unique minimum on each feasible subproblem. Assume feasibility and existence for all subsets almost surely. For the full fit $\hat z$ write $V_i(\hat z)$ for its probability of violating an independent new block distributed as block $i$. For $x\ge4m$,
\[
     \Pp\left(\sum_i V_i(\hat z)>x\right)\le 6\,2^m e^{-x/4}.
\]
\end{lemma}
\begin{proof}
The negative objective gradient belongs to the normal cone generated by active constraints at the optimum. Opposite inequalities may represent an equality. By conic Carathéodory, at most $m$ normals suffice. Keeping their blocks preserves the optimum by the same first-order condition, including for every intermediate subset. Choose a support by a fixed tie rule.

Independently include each block in a training subset with probability $1/2$. Given the data, the support is included with probability at least $2^{-m}$. Write $R=\sum_i V_i(\hat z)>x$. Conditional on including the support, expected violation mass on the omitted blocks is at least $(R-m)/2\ge3R/8$, and it is bounded by $R$. It thus exceeds $R/4$ with probability at least $1/6$. On this event the training fit equals the full fit, passes every omitted constraint and has omitted violation mass above $x/4$. Conversely, conditional on the split and training data alone, any such training fit passes the omitted blocks with probability at most $\prod_{\rm omitted}(1-V_i)\le e^{-x/4}$. Compare the bounds.
\end{proof}

\begin{proof}[Changing-order upper bounds of Theorem~\ref{th:order}]
Apply Lemma~\ref{lem:stable} with $m=k$. For the mean violation $\ol V=n^{-1}\sum_i V_i(\fitp)$, integration gives $\E\ol V^2\le Ck^2/n^2$. For either design in Lemma~\ref{lem:prefix},
\[
       c\min(1,k\norm{\fitp-p}_2)\le \ol V+2k\Delta .
\]
With $\Delta\le1/n$ and $n\ge Ck$, the probability that the right side reaches $c$ is at most $Ce^{-c'n}$ by the tail bound. On the complementary event \eqref{eq:metric} bounds the divergence by $C(\ol V+2k\Delta)^2/k$. On the exceptional event it is at most $\log(A/a)$. This proves the rate.
\end{proof}
The mechanism has a cost. A sampler whose output is very sensitive to small changes of the probabilities is informative when replayed. The same sensitivity can be undesirable if the purpose of sharing randomness is to maximize agreement between two models.

\section{Converse bounds}\label{sec:lower}
\subsection{How much can one inverse draw reveal?}
Let $r=\lfloor k/2\rfloor$. Split the named labels into pairs. For independent uniform signs $\sigma_h$, set
\[
          p_{2h-1}=1/k+\delta\sigma_h,\qquad
          p_{2h}=1/k-\delta\sigma_h ,
\]
leaving the last mass unchanged if necessary. Take $\delta=c/(n\sqrt k)$ with sufficiently small $c$. This prior belongs to the envelope for $n\ge k$.

Conditional on the design, each interior boundary at rank $j$ differs from $j/k$ by a Rademacher sum of at most $r$ terms of magnitude $\delta$. At a fixed uniform value $u$, the probability over signs that the boundary comparison differs from its value at the uniform distribution is at most $\exp[-c_0|u-j/k|^2/(k\delta^2)]$ by the exponential moment bound for signs. The entropy of that comparison is at most a constant times the square root of this bound, since binary entropy satisfies $h(x)\le C\sqrt{\min(x,1-x)}$. Integrating over $u$ costs at most $C\sqrt{k}\,\delta$ nats per boundary.

Each label is determined by its $k-1$ comparisons. By subadditivity the information about the signs in all observations, including exact uniforms, is at most $Cnk\sqrt{k}\,\delta=Cck$. This argument allows a different order for every observation and does not require independent orders. For small $c$ the expected number of incorrectly inferred signs is at least $c_1 k$. Indeed $\sum_h I(\sigma_h;\text{data})\le I(\sigma;\text{data})$ and each advantage over chance is bounded by $\sqrt{I(\sigma_h;\text{data})/2}$. Decode signs by comparing paired fitted masses. Each reversal incurs squared Euclidean error at least $2\delta^2$. By \eqref{eq:metric}, applied to the posterior mean, risk is at least $c_2 k^2\delta^2\asymp k/n^2$. This proves the changing-order lower bound.

\subsection{One order and a file without uniforms}
In a fixed deterministic order put pairs at adjacent positions. Changing a single sign changes one boundary by $2\delta$. The total variation between the two laws including exact uniforms is at most $2n\delta$ by replay with the same uniforms. With $\delta=c/n$, testing even given all other signs forces a constant probability of error. For the upper bound bracket each $F_j$ by the largest uniform returning a rank at most $j$ and smallest returning a larger rank, using endpoints 0 and 1 if necessary. For either gap the probability of exceeding $t$ is at most $e^{-nt}$. For cells, use the largest lower endpoint on the first side and the smallest upper endpoint on the other. This increases either gap by at most $\Delta$. Take midpoints, difference consecutive boundaries and project onto $\Pc_k$ in Euclidean distance. Each boundary has mean square error $O(n^{-2})$, differencing costs at most a factor four in summed squared error, and projection cannot increase error. Apply \eqref{eq:metric}.

For the ordinary file, one sign change has product divergence at most $C n k\delta^2$ by \eqref{eq:metric}. Take $\delta=c/\sqrt{nk}$, apply Pinsker and the same testing argument. Projecting the frequency vector gives the matching upper bound by its total variance of at most $1/n$.

The fixed-order lower bound also applies when one random permutation is chosen independently and reused. Use a design-independent prior uniform on the simplex slice $|p_i-1/k|\le\gamma/k$ for small constant $\gamma$. For an adjacent pair, condition on all other masses. Its first mass is uniform on a segment of length $2\gamma/k-|p_i+p_j-2/k|$. By exchangeability and the zero sum of deviations, the second moment of the sum deviation is at most $2\gamma^2/k^2$. Thus with constant probability the segment has length at least $(2-\sqrt3)\gamma/k$ by Markov. Integrate binary testing over first masses separated by $c/n$ in that segment. The common integration range covers at least half the segment for small $c$, each coupled pair has disagreement probability at most $c$, and each point is counted at most twice. This gives squared error at least $c'/n^2$ per pair. Sum over disjoint pairs and apply \eqref{eq:metric}.

\subsection{Few observations and few visible bits}
\begin{proof}[Proof of Theorem~\ref{th:obs}]
Choose independent positive $v_i$ with common density supported on $[1-\eta,1+\eta]$, vanishing at the endpoints with finite location Fisher information $I_0$. A rescaled squared cosine works. Take $\eta$ small so $p_i=v_i/\sum_j v_j$ belongs to $\Pc_k$. Define centered log probabilities $w_i=\log v_i-k^{-1}\sum_j\log v_j$.

Condition on the order list and uniforms. Each label file specifies a polytope in $v$ cut out inside the support cube by at most $2n$ inequalities. Multiplication by $\sum v_i$ makes each comparison linear. On this cell take $P$ the orthogonal projection onto the complement of the constraint normals and the all-ones vector. Then $\operatorname{rank}P\ge(k-2n-1)_+$. Write $f$ for the prior density and $s_v=\nabla\log f$. For an estimate $\hat w$ from the file and fixed public data, integrate the divergence of $fP(\hat w-w)$ separately on each full-dimensional cell. There is zero boundary flux since $P$ kills the constraint normals and $f$ vanishes on the cube boundary. Summing gives
\[
 \E[(\hat w-w)^\top P s_v]=\E\trc(P\nabla w)
     =\E\trc(P\diag(1/v_i))\ge (k-2n-1)_+/(1+\eta).
\]
Cauchy--Schwarz and $\E\norm{s_v}_2^2=kI_0$ give squared error at least $c(k-2n-1)_+^2/k$. Take $\hat w$ from the posterior mean of $p$. Since centering contracts and $\log$ is $k/a$-Lipschitz on the coordinate range, \eqref{eq:metric} proves the first bound.

For the second bound take $p_1,\ldots,p_{k-1}$ uniform in the cube of half-width $h=c/\sqrt{nk}$ about $1/k$, conditioned on the last mass also lying within $h$ of $1/k$. The unconditioned sum of deviations is symmetric unimodal by convolution, with variance $(k-1)h^2/3$. By Chebyshev at least half its mass lies within $2\sqrt k h$ of zero. Cover this interval by $O(\sqrt k)$ intervals of length $2h$. The central interval has maximal mass, so conditioning costs at most $\frac12\log k+O(1)$ nats of differential entropy. Prior entropy of the first $k-1$ coordinates is at least $(k-1)\log(2h)-O(\log k)$.

By comparison to uniform labels the file has information at most $Cnk^2h^2=O(k)$ conditional on the order design. Observing an extra $B$ bits adds at most $B\log 2$. If $D$ denotes total mean squared error on the first $k-1$ coordinates, conditional differential entropy is at most
$\frac{k-1}{2}\log(2\pi e D/(k-1))$ by Gaussian maximal entropy. Subtract information from prior entropy and solve to get $D\ge c' k h^2 2^{-2B/(k-1)}$. The posterior mean and \eqref{eq:metric} complete the proof.
\end{proof}

\section{How many orders must be stored?}\label{sec:bank}
A fresh permutation is often harder to share than a uniform. The practical watermark of Kuditipudi et al.\ \cite[Section 2.4.2]{kuditipudi} reuses a permutation. We can price the intermediate case. Count orders up to rotation and reversal, so that choosing a new start or direction around a stored circle is free in this count.

\begin{theorem}[Reusable orders]\label{th:bank}
Let $L\ge1$ be an integer. Among preassigned schedules using at most $L$ circular orders, for $n\ge Ck$ the optimum minimax expected forward KL satisfies
\[
           \inf_{\rm schedules}\rr\asymp
                    \frac{k^2}{n^2\min\{L,k\}} .
\]
The lower bound allows exact uniforms, arbitrary rotations and reversals of each circle, arbitrary frequencies and random schedules independent of the uniforms and the parameter. The upper bound uses at most $L$ ordinary permutations repeated periodically and holds with cell widths at most $1/n$.
\end{theorem}

In particular, as $k$ grows, using all $k$ rotations of one order cannot achieve the gain from $k$ well-chosen orders. A list of $\Theta(k)$ genuinely different circular arrangements is needed for the best rate, and a list of that size suffices with a suitable design. The count alone does not certify any particular list.

\subsection{Counting regions cut by a finite set of orders}
Set $d=\lfloor k/2\rfloor$ and $M=\min(L,k)$. Use the uniform prior on the cube $Q=(-\eta/k,\eta/k)^d$ of pair perturbations
$p_{2h-1}=1/k+x_h,\ p_{2h}=1/k-x_h$ with the odd leftover label, if any, unchanged. Fix $0<\eta<\min(1-a,A-1)$. Condition on the entire schedule. Each of the $k-1$ internal boundaries for observation $i$ gives an affine hyperplane in $x$, with right side $U_i-j/k$ at rank $j$. A zero normal imposes no cut almost surely. Each open cell of the arrangement inside $Q$ determines the answers.

\smallhead{A determinant bound.}
For any $r$ rows and $r$ columns of this normal matrix, the absolute determinant is at most $(2\sqrt{eM})^r$. Apply the determinant inequality for unions due to Matou\v{s}ek \cite[Lemma 4]{matousek}. Before pairing, a row is an arc indicator in one circular order. Fix an anchor label. Complement each arc containing the anchor, which changes only the sign of the paired row. The resulting arcs in each circle are intervals in the linear order cut at the anchor. Any square submatrix from one circle, before pairing, has determinant of magnitude at most one. Sorting the selected columns leaves consecutive ones in every row. Taking successive column differences leaves at most two nonzero entries per row, of opposite signs if both occur. Expand along a row with at most one entry, or use the zero row sums in the remaining case.

Expanding the $r$ paired column differences produces at most $2^r$ unpaired determinants. For each resulting matrix $B$, group its rows by the $t\le\min(L,r)$ used circles into blocks $B_s$ of sizes $r_s$. The block determinant inequality for the Gram matrix and Cauchy--Binet give
\[
  |\det B|^2\le \prod_s\det(B_s B_s^\top)
     \le\prod_s\binom r{r_s}\le (e t)^r .
\]
Indeed $\sum_s (r_s/r)\log(r/r_s)\le\log t$. This proves the bound.

\smallhead{Expected number of cells.}
Let $N_Q$ count the full-dimensional regions within the open cube. Inserting the hyperplanes one at a time bounds this count by the number of subsets with independent normals whose common intersection meets $Q$, including the empty subset. Each new cut adds at most the region count of the earlier cuts restricted to that hyperplane and the window. Iterate in the restricted space, retaining only proper cuts. Independence of the restricted normals corresponds to independence after adjoining the new normal.

Two boundaries from the same observation cannot intersect in $Q$ since all probabilities are positive. For $r$ different observations and one selected boundary per observation, the independent right sides have joint density bounded by one. The chance of intersection with $Q$ is at most the volume of its image under the $r$ selected rows. This image is a sum of $d$ segments. Its volume is $(2\eta/k)^r$ times the sum of the absolute $r$-column minors \cite{zonotope}. The formula follows by adjoining one segment at a time. The added volume equals the segment length times the projected volume perpendicular to it, giving the determinant expansion by induction. Thus
\[
 \E N_Q\le\sum_{r=0}^d \binom nr(k-1)^r
          \binom dr (2\eta/k)^r(2\sqrt{eM})^r,\qquad
 (\E N_Q)^{1/d}\le C\left(1+\frac{n\sqrt M}{d}\right).
\]
For the second bound use $\binom nr\le(en/r)^r$, $(d/r)^r\le e^{d/e}$ for $r>0$, and sum the binomial coefficients in $d$. This calculation does not grant independent uniforms to different boundaries of one draw.

\smallhead{From volume to risk.}
Given the uniforms, even a decoder told the cell faces a uniform law on the cell. For a cell of volume $v$, the mean squared Euclidean error in $x$ is at least $c d v^{2/d}$. A ball centered at the estimate minimizes the integral of squared distance at fixed volume, and the volume of the unit ball is at most $(C/\sqrt d)^d$. Weighting by cell volume and applying Jensen first to the cells and then to the randomness gives mean squared error at least
$c d (2\eta/k)^2(\E N_Q)^{-2/d}$.
The Bayes forward-KL estimate is the posterior mean and preserves the paired parametrization. Equation~\eqref{eq:metric} multiplies this error by at least $k/A$. The bound is uniform over schedules under the same prior. It gives
\[
                        \rr\ge c(1+n\sqrt M/k)^{-2}.
\]
This also explains why a prior tailored to the adjacent pairs of one fixed order is unnecessary.

\subsection{A construction using local permutations}
Let $M=\min(L,k)$ and let $D$ be a sufficiently large integer constant. For $M<2D$ the fixed-order estimator suffices after changing the constant. Otherwise partition the labels into consecutive blocks of size $m_0=\lfloor M/D\rfloor$ and one possible smaller last block. Keep the block order fixed. Use a list of $M$ permutations of the positions in a block, shared by all blocks of the same size. Use a separate list for a shorter block. Concatenate the block permutations at each list index and repeat the resulting global list cyclically.

For a block of size $m$ the unknowns are its initial cumulative mass $h$ and its $m$ probabilities $w$. Each observation supplies every comparison between $U_i$ and
\[
                h+\langle v_{\pi_i,j},w\rangle,\qquad 0\le j\le m ,
\]
where $v_{\pi,j}$ is the indicator of a within-block prefix. Indeed the rank of the observed label determines all the comparisons, even if it lies in another block. As in \eqref{eq:slabs}, loosen each comparison to the appropriate end of the observed cell. Fit by minimum squared norm on these halfspaces with $a/k\le w_l\le A/k$, $h\ge0$ and $h+\sum w_l\le1$.

\smallhead{Choosing the list.}
There exists a list of length $M\ge Dm$ on which the average over orders and ranks $0,\ldots,m$ of
$\min(1,|b+\langle v_{\pi,j},x\rangle|)$
is at least an absolute constant for every $(b,x)$ on the unit sphere of $\mathbb R^{m+1}$. For a uniform permutation and rank, use the Bernoulli mixture from Lemma~\ref{lem:prefix}. Write $s=\sum_l x_l$ and $Z=b+\sum_l x_l I_l$. Conditional on $T\in[1/4,3/4]$, direct integration gives
\[
        \E Z^2=(b+s/2)^2+s^2/48+11\norm x_2^2/48
            \ge c(b^2+s^2+\norm{x}_2^2).
\]
At fixed $T=t$ the centered independent sum $Z-b-ts$ has fourth moment at most $4\norm{x}_2^4$ by expansion. Thus $\E Z^4\le C(b^2+s^2+\norm{x}_2^2)^2$ on the middle half. Paley--Zygmund gives the population lower bound. The same symmetrization and contraction as before with rows $(1,v_{\pi,j})$ costs $C\sqrt{(m+1)/M}$. This proves existence, and full cycles account for at least half the $n$ observations.

\smallhead{Estimating the block.}
Write $(b,x)$ for the fitted errors in $(h,w)$. In each order the true cuts are spaced by at least $a/k$. Each displaced cut contributes a segment of length at least the smaller of its absolute displacement and $a/(3k)$, starting at the true cut toward the fitted one. These segments are disjoint and would violate an exact comparison. Coarsening costs at most $2(m+1)\Delta$ by a union bound, where $\Delta$ is the maximum cell width. Scaling the unit-sphere estimate gives
\[
              c m\min\{1/k,\norm{x}_2\}
                 \le \ol V+2(m+1)\Delta .
\]
Here $\ol V$ is the average over design positions of the probability that at least one constraint of this block fails on a fresh draw. Lemma~\ref{lem:stable} in dimension $m+1$ gives $\E\ol V^2\le C m^2/n^2$. For $n\ge Ck$ and $\Delta\le1/n$, the probability that the right side reaches $cm/k$ is at most $C\exp(-c'nm/k)$. On this event use $\norm x_2^2\le C m/k^2$, whose contribution is at most $C/n^2$. On its complement the displayed inequality gives the same bound in expectation.

Sum over the at most $C k/M$ blocks and project the concatenated mass estimates in Euclidean distance onto $\Pc_k$. Projection cannot increase their distance to the teacher. Equation~\eqref{eq:metric} proves the upper bound in Theorem~\ref{th:bank}. The construction needs a good list only for one or two block sizes. Its existence proof does not supply a fast deterministic test that a particular list is good.

\section{Why a full Gumbel vector can yield less}\label{sec:gumbel}
The Gumbel-max comparison illustrates the role of the \emph{joint law}. With shared randomness the Gumbel coupling tends to keep tokens stable. The inverse transform designs above often change them.

\begin{proof}[Gumbel part of Theorem~\ref{th:order}]
Write $E_i=e^{-G_i}$, so the $E_i$ are independent unit exponentials. The winner minimizes $E_i/p_i$. Given a winner, consistency is a family of linear inequalities in candidate masses. Compute any consistent point in $\Pc_k$, allowing ties. Such a point exists and may for example be selected by minimizing its squared norm.

For the lower bound the same exponential race coupled under $p$ and $q$ chooses the same $i$ with probability
\[
   \left[\sum_j\max\{p_j/p_i,q_j/q_i\}\right]^{-1}.
\]
This follows by conditioning on $E_i$ and integrating the independent exponential tails. The denominator is at most $\sum_j\max(p_j,q_j)/\min(p_i,q_i)$. Summing gives disagreement at most $2\TVd(p,q)/(1+\TVd(p,q))$, the familiar coupling bound \cite{angel,daliri}. Thus a sign change in the pair prior has total variation cost at most $4n\delta$ even with all Gumbels. Use $\delta=c/n$ and binary testing as before.

For the upper bound let $z_i=\log(q_i/p_i)$ for any consistent fit. If the true winner is $i$ and the runner-up $j$, consistency forces
\[
       z_j-z_i\le \log\big((E_j/p_j)/(E_i/p_i)\big).
\]
This is a directed inequality. An observation need not give a short edge both ways. Denote the right side by the gap. For $i\ne j$ the probability of these ranks with gap at most $t$ is
\[
        p_i p_j\frac{e^t-1}{1+(1-p_i)(e^t-1)} .
\]
Indeed the first arrival has law $\operatorname{Exp}(1)$ independently of its index. Conditional on $i$ winning at time $u$, the second wait is exponential of rate $1-p_i$ and has index $j$ with probability $p_j/(1-p_i)$. Integrate the probability that the wait is at most $u(e^t-1)$.

Write $M=2\log(A/a)$, an upper bound for the full range of $z$. For $1\le h\le\lfloor k/2\rfloor$, put $s=\min(2h,\lfloor k/2\rfloor)$. Consider all nested sets $H\subseteq S$ of sizes $h,s$. In one direction require a winner outside $S$ and runner in $H$, in the other a winner in $H$ and runner outside $S$. Each event with gap at most $0<t<M$ has probability at least $c ht/k$ by summing the last display over disjoint index pairs. Let $D_h$ be the largest over these sets and directions of the smallest qualifying gap in the sample, truncated at $M$, with missing edges assigned $M$. Counting the choices gives
\[
 \Pp(D_h>t)\le\min\{1,\exp(C h\log(ek/h)-c n h t/k)\}.
\]
Integrating $2t$ times this bound up to $M$, splitting at $C'k\log(ek/h)/n$, yields $\norm{D_h}_{L^2}\le C''(k/n)\log(ek/h)$.

Sort $z$ decreasingly. Use the top $h$ and top $s$ sets in the first direction to obtain $z_{(h)}-z_{(s+1)}\le D_h$. Use the bottom sets in the second direction for the other tail. From either end at rank $j\le\lfloor k/2\rfloor$, double the rank until the capped step crosses a median $\tau=z_{(\lceil k/2\rceil)}$. Monotonicity and the triangle inequality in $L^2$ bound the norm of each deviation from $\tau$ by
\[
      C(k/n)\log^2(ek/j).
\]
The bounds hold simultaneously for all consistent fits since the union covered every pair of sets. Finally, with $\E_p$ here denoting a sum weighted by the entries of $p$,
\[
  \Dkl(p\|q)=\log \E_p e^{z-\tau}-\E_p(z-\tau)
        \le C_{a,A}\E_p(z-\tau)^2 .
\]
Use $\log u\le u-1$ and Taylor's inequality on $[-M,M]$. Since $p_i\le A/k$ and $k^{-1}\sum_{j=1}^k\log^4(ek/j)$ is uniformly bounded by an integral, expected KL is $O(k^2/n^2)$. This finishes the theorem.
\end{proof}

The proof bounds average spread. Shortest paths through a random metric can carry spurious logarithmic factors if one bounds every coordinate by the worst pair. Related spread bounds for undirected random graphs \cite{spread} use different edge laws. Here the directed inequalities and their dependence come from winning the same categorical race.

\section{One observation per continuous input}\label{sec:conditional}
So far the teacher used one distribution repeatedly. Now let $X$ have independent uniform coordinates on $[-1,1]^d$. Each new input gets a single draw. Consider the linear probability model
\[
       p_i(x)=\frac{1+\langle \theta_i,x\rangle}{k},\qquad
       \sum_{i=1}^k\theta_i=0,\qquad \max_i\norm{\theta_i}_1\le\tfrac12 .
\]
Training inputs are iid and independent of design and sampling randomness. Test loss is forward KL averaged over an independent input and training data. The minimax convention is unchanged. Put $m=kd$. The parameters have $d$ linear dependencies, immaterial to the rate.

\begin{theorem}[Conditional teacher]\label{th:conditional}
For changing orders the minimax expected test loss is
\[
             \asymp \frac{kd^2}{n^2}\quad
             \text{if } n\ge C\max(kd,\sqrt k\,d^{3/2}).
\]
The upper bound uses independent uniform orders or a deterministic list. The lower bound allows every preassigned list. For any fixed deterministic order minimax test loss is
\[
             \asymp \frac{k^2d^2}{n^2}\quad
             \text{if } n\ge C k d^{3/2}.
\]
The upper bounds hold with width-$1/n$ cells and the lower bounds with fully visible uniforms.
\end{theorem}
\begin{proof}
For two coefficient matrices differing by $H$, the mean squared Euclidean difference of prediction vectors is $\norm{H}_F^2/(3k^2)$. By \eqref{eq:metric} expected test KL is comparable to $\norm{H}_F^2/k$. The posterior mean predictor under any prior on the matrices has this form since the model is affine and the parameter set convex.

\smallhead{Changing-order upper bound.}
Apply \eqref{eq:slabs} at the observed $X$ and minimize squared Frobenius norm over the resulting polytope. Every constraint is linear in the unknown entries. Row $\ell_1$ bounds can be represented by finitely many halfspaces. The violation bound in Lemma~\ref{lem:stable} holds with $m=kd$. For each fixed test input, Lemma~\ref{lem:prefix} lower bounds average disagreement by $c\min(1,\norm{HX}_2)$. This is true also for a single deterministic list chosen independently of the inputs since its guarantee holds simultaneously over all probability pairs. To average in $X$, expand moments to obtain
\[
   \E\norm{HX}_2^2=\norm H_F^2/3,\qquad
   \E\norm{HX}_2^4\le C\norm H_F^4 .
\]
For the second bound apply the scalar fourth moment bound to each row and Cauchy--Schwarz to cross terms. Paley--Zygmund now gives mean disagreement at least $c'\min(1,\norm H_F)$. As in Section~\ref{sec:shift}, $\E\ol V^2=O(m^2/n^2)$ and the cell allowance is at most $2k/n$. Outside an exponentially small event we have $\norm H_F\le C(\ol V+2k/n)$. Use bounded loss on the exception to get $O(m^2/(kn^2))$.

\smallhead{Fixed-order upper bound.}
Estimate each cumulative function separately as $j/k+\langle \beta_j,x\rangle$, imposing that it stays in $[0,1]$ throughout the cube. The rank supplies a binary comparison for every $j$. Require the corresponding affine function to lie above the cell's lower endpoint if the rank is at most $j$, and below its upper endpoint otherwise. Minimize squared coefficient norm for each of these $d$-dimensional problems. For a coefficient error $v$, mean disagreement is $\E|\langle v,X\rangle|\ge c\norm v_2$ by the same moment argument. There is only one boundary per binary problem, so the cell allowance is $2/n$. Lemma~\ref{lem:stable} gives expected squared coefficient error $O(d^2/n^2)$ per boundary. Difference consecutive fitted cumulative functions and project the resulting vector at prediction time onto $\Pc_k$ with $a=1/2,A=3/2$. Its integrated squared error is $O(kd^2/n^2)$. Apply \eqref{eq:metric}.

\smallhead{Both lower bounds.}
Use independent signs $\sigma_{hl}$ for $1\le h\le\lfloor k/2\rfloor$ and $1\le l\le d$. In each pair let rows of the coefficient matrix be $\lambda\sigma_h$ and $-\lambda\sigma_h$, with any unpaired row zero. For an arbitrary order, given any input, each cumulative boundary fluctuates about $j/k$ by a sign sum with squared coefficient norm at most $d\lambda^2/k$. Repeating the integrated binary entropy calculation of Section~\ref{sec:lower} gives information at most $C n k\lambda\sqrt{d/k}$. Choose $\lambda=c\sqrt{kd}/n$, making this a small fraction of the bit count. In the single fixed order pair adjacent labels. Then every boundary either stays fixed or has squared coefficient norm at most $d\lambda^2/k^2$. Information is at most $C n\lambda\sqrt d$, and we can take $\lambda=c k\sqrt d/n$. In both cases the stated lower bound on $n$ ensures $d\lambda\le1/2$. A constant fraction of the signs are misclassified on average. Comparing the two fitted row entries at each coordinate gives squared Frobenius error at least $2\lambda^2$ per mistake. Applying the posterior mean identity at the beginning gives test risk at least $c'd\lambda^2$, as claimed.
\end{proof}

The order improves the precision of the same number of linear constraints. Each response still has only two boundary tests for its own rank. The design makes a displacement of the conditional law visible in many possible locations of a random uniform. The proof uses realizability, an envelope on every probability and a linear parameterization. A misspecified high-dimensional network need not have any feasible parameters.

\begin{corollary}[Conditional prediction with reusable orders]\label{cor:condbank}
With the same linear model, let $M=\min(L,k)$. Under the order budget of Theorem~\ref{th:bank}, the optimal minimax test loss is
\[
     \asymp\frac{k^2 d^2}{n^2 M}\qquad
     \text{if }\quad n\ge C\max\{kd,kd^{3/2}/\sqrt M\}.
\]
The visibility conventions are the same as in Theorem~\ref{th:bank}.
\end{corollary}
\begin{proof}
For the converse put $q=d\lfloor k/2\rfloor$ independent uniform parameters in a cube of half-width $\eta/d$, where $0<\eta<1/2$. Use them as the coefficients of the odd rows in the pairs, their negatives as the even rows, and zero for a leftover label. Condition on the schedule and all inputs. The old arc rows now have a feature index on each column. Before pairing, the column of label $j$ and feature $l$ has entry $X_{il}/k$ times the arc indicator in observation $i$.

Each $r$-minor is bounded by $(C\sqrt{Md}/k)^r$. Indeed, for $L\le k$ expand the paired columns and use the Gram argument of Section~\ref{sec:bank}. Within each circle, for each square minor of a row block, group the selected columns by feature and order labels within each group starting at the anchor. Successive column differences separately in each group leave at most two entries per feature in each row, each of size at most $1/k$. Hadamard bounds an order-$h$ minor there by $(\sqrt{2d}/k)^h$. The Gram argument contributes at most $(eL)^{r/2}$, and expansion costs $2^r$. For $L>k$ use Hadamard directly on the paired rows of length at most $q$, with entries bounded by $1/k$.

The same cell count in dimension $q$ replaces the cube width by $2\eta/d$ and the minor base by $C\sqrt{Md}/k$. It gives
\[
       (\E N_Q)^{1/q}\le C\left(1+\frac{n\sqrt M}{kd^{3/2}}\right).
\]
The ball argument and the test metric give Bayes risk at least
$c\,d^{-1}(1+n\sqrt M/(kd^{3/2}))^{-2}$, as required. The factor $1/d$ comes from $q$ coordinates of width proportional to $1/d$ and a test metric proportional to squared coefficient error divided by $k$.

For the upper bound use the same block lists as in Section~\ref{sec:bank}, using the fixed construction for bounded $M$. In a block of $s$ labels with $j$ earlier labels, fit a starting function $(j+\langle v,X\rangle)/k$ and $s$ coefficient rows. Require the start to be nonnegative, the end to be at most one on the entire input cube, and each row to have $\ell_1$ norm at most $1/2$. These restrictions are polyhedral by testing the vertices of the cube. Each observation imposes all block comparisons as before. Jointly minimize the sum of squared norms of the starting vector and coefficient rows. The true parameters are feasible.

For a block coefficient error $H$ on the $s$ rows, apply the affine prefix bound pointwise in $X$ and average using the moment estimates above. The unknown starting error is allowed in the affine bound. This gives
\[
                c(s/k)\min(1,\norm H_F)
                           \le \ol V+2(s+1)/n .
\]
Lemma~\ref{lem:stable} now has dimension $(s+1)d$, so $\E\ol V^2\le C s^2d^2/n^2$. The probability of the right side reaching $cs/k$ is at most $C e^{-c'ns/k}$ for $n\ge Ckd$. Since $\norm H_F^2\le s$, the contribution of this event is $O(k^2d^2/n^2)$ per block. The displayed inequality gives the same bound on the complement. Concatenate the estimates and project onto the original coefficient class in Frobenius norm. Sum over $O(k/M)$ blocks and divide by $k$ for test loss.
\end{proof}

\section{A one-pass learner for fresh orders}\label{sec:online}

The feasible-set estimators can require a large optimization. A simple projection scheme gets the same rate after a longer initial phase. The projection rule is classical. Selecting a violated inequality and projecting onto its halfspace is central to Kaczmarz--Motzkin methods \cite{skm}. Rangan and Goyal \cite{rg} and Powell \cite{powell} already studied recursive reconstruction from frame coefficients with bounded noise, including inverse-square mean error for random frames. There is also extensive work on dithered one-bit sensing and gradient recovery \cite{orka,chen}. Here a fresh row is chosen by a categorical event involving the unknown target. The guarantee below uses that dependence.

Write the probabilities as $\mathbf 1/k+W_*X$. For the constant model take $d=1$, $X=1$ and $W_*=p-\mathbf 1/k$. In Section~\ref{sec:conditional} use $W_*=\theta/k$. Initialize $W=0$. Maintain $\mathbf 1^\top W=0$, allowing signed intermediate scores. On each fresh example of rank $j$ impose only the two halfspaces in \eqref{eq:slabs}, evaluated at $\mathbf 1/k+WX$. If neither is violated, do nothing. Otherwise select the larger positive violation in probability units, breaking ties by a fixed rule. The update uses no future examples or future orders. For its prefix $P$, let
\[
          G_P=(\ind_P-|P|\mathbf 1/k)X^\top .
\]
For a violation of size $v$ subtract $vG_P/\norm{G_P}_F^2$ if the prefix is too high and add it if too low. A zero normal cannot be violated. At prediction time project the output onto the probability envelope, with $a=1/2$ and $A=3/2$ for the conditional model. Training uses $O(kd)$ arithmetic per example and $O(kd)$ working space, including the current order. It never stores a list of past constraints.

\begin{theorem}[One pass]\label{th:stream}
For independent fresh uniform orders and cells of maximum width $\Delta$ the expected test KL after $n$ examples is at most
\[
         C\left(\exp[-c n/(kd)]+\frac{kd^2}{n^2}+k\Delta^2\right).
\]
Consequently, with $\Delta\le1/n$ the upper rate $O(kd^2/n^2)$ holds for $n\ge Ckd\log(2k)$. Matching the conditional lower bound also requires its sample-size condition. The same guarantee holds for independent sampling with replacement from a suitable fixed list of $C'k$ permutations. We make no online claim for cyclic traversal of the list.
\end{theorem}
\begin{proof}
Condition on the current iterate and write $R=\norm{W-W_*}_F$. Projection preserves column sums. As the true matrix belongs to the halfspace, squared error decreases by at least $v^2/\norm{G_P}_F^2\ge v^2/(kd)$. The inactive case also gives monotonicity.

For $R>0$, the moment bound in Section~\ref{sec:conditional} gives $\norm{(W-W_*)X}_2\ge c_0 R$ with constant probability, trivially so in the constant model. Conditional on such an input, the random-prefix calculation of Lemma~\ref{lem:prefix} gives an expected count of at least $c_1 k$ internal cuts with displacement of magnitude at least $c_2 R$. Both endpoints have zero displacement. The count also holds under uniform sampling from the list constructed in that lemma, since a lower bound on the mean capped at one implies a constant fraction above half that bound. Independence of the next list index from the current iterate is essential to this step. For each such cut take an open segment starting at the true cut, toward the fitted cut, of length
\[
                       \min\{a/(3k),c_2 R/3\}.
\]
The segments are disjoint and stay inside the neighboring true token intervals. If the uniform lands in one, the corresponding cut is one of the two inequalities received from that token. Its exact violation is at least $2c_2R/3$, even if the fitted scores are negative elsewhere. Cell uncertainty reduces it by at most $\Delta$. Hence for $R\ge C_0\Delta$ the probability of a violation of size at least $cR$ is at least $c\min(1,kR)$.

Put $S_t=\E R_t^2$. When $S_t\ge 2C_0^2\Delta^2$, the event $R_t^2\ge S_t/2$ carries at least half of $S_t$ in second moment. Applying the preceding estimate on this event gives
\[
              S_{t+1}\le S_t\left(1-\frac{c}{kd}
                                    \min(1,k\sqrt{S_t})\right).
\]
The sequence never increases. Until $S_t$ reaches either $1/k^2$ or $2C_0^2\Delta^2$, whichever is larger, it decays geometrically from $S_0\le C/k$. If this phase lasts at least half the observations, its final value is bounded by $(C/k)\exp[-c'n/(kd)]$. Otherwise either the cell floor is reached or, below $1/k^2$ and above that floor, $1/\sqrt{S_t}$ increases by at least $c'/d$ per step. Thus $S_n\le C(\Delta^2+d^2/n^2+k^{-1}\exp[-c'n/(kd)])$. The projected test vector has expected squared error at most $S_n$. Apply \eqref{eq:metric}.
\end{proof}

\section{An exact example with an irrelevant label}\label{sec:example}
Even one unknown scalar can exhibit an order effect. Attach an independent uniform mark in $\{1,\ldots,m\}$ to a Bernoulli label with probability $\theta\in I=[1/4,3/4]$. There are $m$ tokens of type $+$, each of probability $\theta/m$, and $m$ of type $-$, each of probability $(1-\theta)/m$. The marks alone are ancillary. Compare all fixed inverse transform orders given the exact uniforms.

\begin{theorem}[Grouping versus interleaving]\label{th:group}
For a uniform prior on $I$ and squared error, grouping all positives before all negatives minimizes Bayes risk for every $n,m$. Alternating the types maximizes it. The alternating experiment has minimax squared risk of order $n^{-2}$ independently of $m$. For a grouped order minimax squared risk has order
\[
 \begin{cases}
 m^{-1},&n=1,\\
 \log(em)/m^2,&n=2,\\
 (nm)^{-2},&n\ge3 .
 \end{cases}
\]
\end{theorem}

\begin{proof}
Let $B(\theta,\theta')$ denote the length of the set where one uniform returns the same token at both parameters. Since the boundaries are affine, the parameter set compatible with a fixed file and its uniforms is an interval. The posterior is uniform on this interval. For fixed uniforms the distinct files partition $I$ into intervals of lengths $w_l$, up to endpoints, giving conditional Bayes risk $\sum_l w_l^3/(12|I|)$. The integral of $|\theta-\theta'|$ over the square of one such interval is $w_l^3/3$. Thus the exact Bayes risk is
\begin{equation}\label{eq:collision}
    \frac{1}{4|I|}\int_I\int_I |\theta-\theta'| B(\theta,\theta')^n\,d\theta\,d\theta' .
\end{equation}

Walk along the ordered labels with a $+1$ step on a positive type and a $-1$ step otherwise. The walk starts and ends at zero. Let $b_h$ count steps going from absolute height $h$ to $h+1$, which equals the count in the reverse direction. For $\theta'=\theta+t\ge\theta$,
\begin{equation}\label{eq:walk}
       B(\theta,\theta+t)=\frac1m\sum_{h=0}^{m-1} b_h
             \big[(\theta-ht)_+ +(1-\theta-t-ht)_+\big].
\end{equation}
Indeed the cumulative boundary at a given position has slope equal to the signed walk height divided by $m$. In a positive excursion the outward step at $h$ has overlap $(\theta-ht)_+/m$ and the returning step has overlap $(1-\theta-t-ht)_+/m$. In a negative excursion the two terms switch. Each excursion returns through every edge it crossed outward.

The weights $b_h$ sum to $m$. Reaching any height requires visiting every lower height. Thus the sorted list of outward starting heights has $j$th entry at most $j-1$, with equality for all $j$ in the grouped order. The smallest possible list is all zeros, realized by alternating. Each summand decreases with height. Equations \eqref{eq:collision} and \eqref{eq:walk} prove the exact ordering. For alternation $B=1-t$. For positive-first alternation the observed uniform reduces to a Bernoulli comparison at the fractional part of $mU$. Negative-first alternation uses its reflection. More generally, any sequence of opposite-type pairs maximizes overlap. Bracketing and two-point testing give the scalar rate.

In the grouped case $b_h=1$ for all $h$. For $0\le t\le 1/(4m)$ the overlap is exactly $1-mt$ for all admissible pairs. For $1/(4m)\le t\le1/2$ it is at most $\min(3/4,C/(mt))$. This follows by monotonicity and counting the nonzero terms. For the lower bound when $1/m\le t\le1/8$, retaining $0\le h\le1/(8t)$ gives $B\ge c/(mt)$. The admissible $\theta$ range has length bounded below for $t\le1/8$. Substituting in \eqref{eq:collision}, integration for $0<t<c/(mn)$ gives $\Omega((mn)^{-2})$ always. The second range gives the stronger orders for $n=1,2$ for large $m$. Bounded $m$ is absorbed by constants.

For an upper bound choose the feasible interval midpoint. For a fixed true $\theta$, if its right extension exceeds $t$, the file agrees at $\theta+t$, and likewise on the left. Integrating the two tail bounds costs at most a constant times the integral of $t B^n$ using the uniform upper envelopes. The first range costs $O((mn)^{-2})$ by exponential decay. Between $1/(4m)$ and $2C/m$ the cost is $O((3/4)^n/m^2)$. In the remaining range integrate $t(C/(mt))^n$ up to $1/2$. This costs $O(1/m)$ for one draw, $O(\log(em)/m^2)$ for two and $O(2^{-n}/((n-2)m^2))$ for $n\ge3$, omitting empty ranges.
\end{proof}

The gain here can reach a factor $m^2$ for just three samples. With the uniforms hidden, the independent marks convey exactly zero extra information about $\theta$. The mark's value is useful because it localizes a point within a probability interval. Replacing the marked experiment by a binary sample and appending an independently drawn mark afterward would destroy that localization. The optimal ordering in the theorem concerns the stated Bayes criterion, without asserting a comparison for every prior and loss.

\section{Experiments}
We distinguish the sample complexity claim from three practical questions. Does the trend appear at attainable sizes? Does it survive an actual fit at distinct inputs? What happens when a teacher can send numbers directly? We report Monte Carlo means, including regimes that favor simpler alternatives. Runs used CPU solvers. The random-order protocols simulate a fully known list generated independently of teacher probabilities. The fixed and changing arms use the same hidden uniforms. They can therefore return different labels but have identical product label laws.

\subsection{Recovering a vector}
We drew teachers $p_i=(1+x_i)/k$ in two families. The balanced family has a random half of the $x_i$ equal to $.4$ and the rest $-.4$. The continuous family centers iid uniforms on $[-1,1]$ and scales to maximum absolute contrast $.48$. Both decoders use only the box $|x_i|\le .5$ and zero sum. For each family and $k\in\{8,16,32,64,128\}$ use $n/k\in\{1,2,4,8,16\}$, nested within a replicate. There are 32 replicates through $k=64$ and 16 at $k=128$ per family.

For changing orders solve a linear program for the largest inscribed Euclidean ball in the sum-one affine hull cut by \eqref{eq:slabs} and the envelope. The solver chooses one center in a tie. This practical tie rule differs from the strictly convex proof estimator. For fixed order also use a stronger decoder. Propagate lower and upper bounds on every cumulative value using all observed cells and the permitted size of each increment, by forward and backward passes. Take the midpoint of the lower and upper envelopes and difference. It outperformed fixed-order ball centers on mean KL. A finite uniform is reported by its bin among $n$ equal bins. Endpoints of the closed feasibility constraints are allowed, including where the exact conditional likelihood is zero.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\node[below,graytext] at (0.62,.85) {$8$};
\node[below,graytext] at (2.56,.85) {$16$};
\node[below,graytext] at (4.50,.85) {$32$};
\node[below,graytext] at (6.44,.85) {$64$};
\node[below,graytext] at (8.38,.85) {$128$};
\draw[graytext!16] (.4,1.266) -- (8.65,1.266);\node[left,graytext] at (.36,1.266) {4};
\draw[graytext!16] (.4,2.305) -- (8.65,2.305);\node[left,graytext] at (.36,2.305) {10};
\draw[graytext!16] (.4,3.344) -- (8.65,3.344);\node[left,graytext] at (.36,3.344) {25};
\draw[graytext!16] (.4,4.129) -- (8.65,4.129);\node[left,graytext] at (.36,4.129) {50};
\draw[graytext!16] (.4,4.915) -- (8.65,4.915);\node[left,graytext] at (.36,4.915) {100};
\draw[graytext!16] (.4,5.701) -- (8.65,5.701);\node[left,graytext] at (.36,5.701) {200};
\draw[clay,line width=.95pt] (0.62,5.353) -- (2.56,5.393) -- (4.50,5.522) -- (6.44,5.611) -- (8.38,5.587);
\draw[clay] (0.62,5.183) -- (0.62,5.502);\fill[clay] (0.62,5.353) circle (1.65pt);
\draw[clay] (2.56,5.233) -- (2.56,5.534);\fill[clay] (2.56,5.393) circle (1.65pt);
\draw[clay] (4.50,5.422) -- (4.50,5.614);\fill[clay] (4.50,5.522) circle (1.65pt);
\draw[clay] (6.44,5.552) -- (6.44,5.667);\fill[clay] (6.44,5.611) circle (1.65pt);
\draw[clay] (8.38,5.515) -- (8.38,5.655);\fill[clay] (8.38,5.587) circle (1.65pt);
\node[anchor=west,text=clay,font=\footnotesize] at (8.62,5.587) {Fixed, exact};
\draw[navy,line width=.95pt,dashed] (0.62,5.053) -- (2.56,3.740) -- (4.50,3.182) -- (6.44,2.372) -- (8.38,1.715);
\draw[navy] (0.62,4.892) -- (0.62,5.193);\fill[navy] (0.62,5.053) circle (1.65pt);
\draw[navy] (2.56,3.632) -- (2.56,3.838);\fill[navy] (2.56,3.740) circle (1.65pt);
\draw[navy] (4.50,3.090) -- (4.50,3.268);\fill[navy] (4.50,3.182) circle (1.65pt);
\draw[navy] (6.44,2.317) -- (6.44,2.424);\fill[navy] (6.44,2.372) circle (1.65pt);
\draw[navy] (8.38,1.667) -- (8.38,1.760);\fill[navy] (8.38,1.715) circle (1.65pt);
\node[anchor=west,text=navy,font=\footnotesize] at (8.62,1.835) {Changing, finite};
\draw[pine,line width=.95pt] (0.62,4.649) -- (2.56,3.447) -- (4.50,2.772) -- (6.44,2.009) -- (8.38,1.409);
\draw[pine] (0.62,4.416) -- (0.62,4.842);\fill[pine] (0.62,4.649) circle (1.65pt);
\draw[pine] (2.56,3.317) -- (2.56,3.564);\fill[pine] (2.56,3.447) circle (1.65pt);
\draw[pine] (4.50,2.641) -- (4.50,2.888);\fill[pine] (4.50,2.772) circle (1.65pt);
\draw[pine] (6.44,1.965) -- (6.44,2.052);\fill[pine] (6.44,2.009) circle (1.65pt);
\draw[pine] (8.38,1.349) -- (8.38,1.466);\fill[pine] (8.38,1.409) circle (1.65pt);
\node[anchor=west,text=pine,font=\footnotesize] at (8.62,1.2890000000000001) {Changing, exact};
\node[below,graytext] at (4.6,.29) {Number of categories $k$};
\node[rotate=90,text=graytext] at (-1,3.3) {Mean KL $\times10^5$};
\end{tikzpicture}
\caption{Continuous contrasts at $n=16k$. The fixed decoder uses the midpoint of propagated cumulative bounds. The changing decoder uses the center of a feasible polytope. Finite precision means $\log_2 n$ bits of each uniform. Bars give one Monte Carlo standard error. Both axes use logarithmic scales.}
\label{fig:order}
\end{figure}

\begin{table}[htbp]\centering\small
\caption{Mean KL in units of $10^{-5}$ at $k=128$, $n=2048$. Uncertainty is one standard error over 16 replicates. Ratios use unrounded means.}\label{tab:vector}
\begin{tabular}{llrrr}
\toprule
Family & Uniform & Fixed midpoint & Changing LP & Ratio\\
\midrule
Balanced & Exact & $144.9\pm6.8$ & $4.34\pm.29$ & $33.4$\\
Balanced & 11 bits & $162.9\pm7.6$ & $6.04\pm.34$ & $27.0$\\
Continuous & Exact & $181.0\pm11.2$ & $4.54\pm.23$ & $39.9$\\
Continuous & 11 bits & $197.4\pm9.9$ & $5.94\pm.24$ & $33.2$\\
\bottomrule
\end{tabular}\end{table}
For the continuous family the descriptive log-log slope of changing-order KL against $k$ at $n=16k$ was $-1.01$ using exact uniforms. The $n=k$ regime had much weaker scaling. At $k=n=128$, full-precision changing orders gave $.01343$ for the continuous family. Direct quantization of each contrast to seven bits gave $2.67\cdot10^{-6}$ at the same ID payload. In fact direct messages won across both families and all 25 size combinations in each. They have no obligation to be independent samples.

An independently drawn uniform permutation of 128 categories has entropy about 716 bits, versus seven bits per token. The deterministic existence proof makes this randomness avoidable in principle. It is not an efficient procedure for verifying a proposed schedule. The numerical curves use random schedules and treat them as known. The package includes time measurements, all candidate fits' scores and checks of 8,640 feasible solutions. It also checks \eqref{eq:walk} against direct rational interval intersections at 19,110 combinations of orders and parameter pairs for $1\le m\le6$.

\subsection{Conditional predictor with one reply per input}
We used the model of Theorem~\ref{th:conditional} with $d=4$ and 12 replicates per cell. Raw coefficients are independent uniforms on $[-1,1]$, centered by column and scaled jointly to maximum row $\ell_1$ norm $.46$. Each input is new almost surely. A linear program maximizes a common slack in the two cumulative inequalities, omitting empty and full prefixes and respecting all row and sum constraints. Both order variants have exactly the same objective. Loss is evaluated on 2,048 independent inputs per replicate. The archive also records the exact integrated probability error scaled by $k$.

The fixed oracle control scales the fitted coefficient matrix toward zero using the scalar in $[0,1]$ minimizing true Frobenius error. The blind oracle fits centered one-hot responses by least squares, recenters and rescales into the envelope, then uses the same oracle operation. These controls cannot be computed from the samples alone. For direct messaging at just the ID budget the teacher sends one coordinate of $kp(x)-1$ at $\log_2 k$ bits per input. The coordinate cycles in a known order. Fit each row by least squares, then recenter and rescale if necessary.

\begin{table}[htbp]\centering\small
\caption{Conditional prediction. Entries are mean forward KL times $10^3$. The two LP columns use $\log_2 n$ bits per uniform. The direct column uses a probability message instead of a sampled token and no uniform.}
\begin{tabular}{rrrrrrr}
\toprule
$k$ & $n$ & Fixed LP & Fixed oracle & Changing LP & Blind oracle & Direct\\
\midrule
8 & 64 & 19.6 & 5.26 & 13.1 & 5.42 & 0.648 \\
8 & 128 & 13.9 & 4.74 & 5.81 & 5.22 & 0.206 \\
8 & 256 & 6.96 & 3.17 & 2.50 & 5.42 & 0.0899 \\
16 & 128 & 20.2 & 5.11 & 9.45 & 5.52 & 0.188 \\
16 & 256 & 15.1 & 4.50 & 4.10 & 5.12 & 0.0472 \\
16 & 512 & 10.0 & 3.74 & 1.31 & 4.72 & 0.0193 \\
32 & 256 & 21.3 & 4.41 & 8.53 & 4.63 & 0.0444 \\
32 & 512 & 16.6 & 4.31 & 2.56 & 4.63 & 0.0133 \\
32 & 1024 & 10.7 & 3.81 & 0.736 & 4.50 & 0.00564 \\
\bottomrule
\end{tabular}
\end{table}

At $k=32,n=1024$ the changing LP obtained $.000736\pm.000051$ compared with $.01066\pm.00033$ fixed. Even with oracle shrinkage the fixed estimator gave $.00381\pm.00018$. At $n=256$ the changing LP lost to both oracle controls. A direct message was better at every tested size. The numerical comparison uses practical fits and random teachers. It is separate from the worst-case theorem.

\subsection{A non-flat text teacher}
A byte is predicted in two 16-way steps, first its high four bits, then the low four conditioned on the high four. A public text selects the most frequent 384 states using four previous bytes and the available within-byte prefix. A smoothed suffix teacher is fit on five disjoint texts and mixed with one percent uniform. Two documents train a separate shared 12-coefficient calibration rule per method and seed. The rule uses smoothed logs of decoded and public probabilities and their interactions with public state frequency. Five further documents contribute all 4,600,201 test bytes. The retained dictionary covers $26.02\%$ of test decisions. The rest use a common public fallback. Source texts come from the \href{https://github.com/openai/math/tree/a2bbc6fd79ca59f967fa6599169d1e688ca75185}{OpenAI mathematics archive}. These documents were used in a previous binary study. This is a development benchmark, with no independent replication on another domain.

The median largest probability is $.846$. The box in the preceding experiments would exclude such a teacher. Here both fits impose the known floor $.01/16$, and choose a feasible $q$ near a floored empirical vector $c$ by minimizing $\max_i a_i+\sum_i a_i/16$ with $a_i=|q_i-c_i|/\sqrt{c_i}$. For a fixed order the separate inverse decoder also uses cumulative counts and ordered cell endpoints. Each row gets $n$ tokens and $\log_2 n$ bits per uniform. Each of five seeds selects one random order schedule reused across rows. Fixed order repeats the first permutation.
\begin{table}[htbp]\centering\small
\caption{Teacher KL in nats per retained state and calibrated loss in bits per byte on all text. Both are averaged over five seeds.}
\begin{tabular}{lrrrr}
\toprule
 &\multicolumn{2}{c}{64 draws}&\multicolumn{2}{c}{128 draws}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Signal & KL & Bits/byte & KL & Bits/byte\\
\midrule
Changing labels, no uniforms & .040976 & 3.28013 & .021273 & 3.27414\\
Fixed cumulative inversion & .040882 & 3.27630 & .015141 & 3.27069\\
Fixed LP & .033780 & 3.27745 & .014371 & 3.27107\\
Changing LP & .025857 & 3.27523 & .011683 & 3.27020\\
\midrule
Dependent shifted grid & .013561 & 3.27018 & .007683 & 3.26767\\
Additional iid labels & .017654 & 3.27248 & .008780 & 3.26919\\
Direct four bits per class & .002932 & 3.26573 & .002932 & 3.26573\\
Exact probabilities & 0 & 3.26422 & 0 & 3.26422\\
\bottomrule
\end{tabular}
\end{table}

Teacher KL fell $23.5\%$ and $18.7\%$ from fixed to changing LP, with the same sign in all five seeds at both budgets. The paired calibrated savings were only $.002213\pm.000622$ and $.000874\pm.000421$ bits per byte. Relative to fixed cumulative inversion they were $.001065\pm.000516$ and $.000488\pm.000398$. Full-precision fixed inversion at 128 draws gave $3.27009$, slightly better than the finite changing LP. These standard errors describe seeds with documents fixed.

At 64 and 128 draws the label plus prefix payloads are 640 and 1,408 bits per state. The order lists add 7.5 and 15 bits per state if stored at 45 bits per permutation and shared across 384 states. Spending just the first two payloads on 160 or 352 ordinary labels beat the changing LP on calibrated loss. A direct message at 64 bits per state using an inverse-hyperbolic-sine compander \cite{adler} also won. The predictive losses exclude model storage, communication and computation. They do not establish a compression advantage.

\subsection{Reusing the order list}
We held the decoder fixed within each test and varied the public schedule. The constant teacher uses the global LP center throughout. The conditional teacher uses the same global margin fit throughout. A list of $L$ independent permutations is drawn once and repeated cyclically. In the local variant each entry instead permutes $L/4$ positions the same way within every consecutive block, capped at the alphabet size. We include a deterministic rotation through all starting positions as a control. These implement scheduling choices, without certifying the random lists or fitting local nuisance parameters separately.

Across four independently generated lists with three conditional trials each, $k=32$, $d=4$, $n=1024$ and ten visible bits, the mean losses for one fixed order, its 32 rotations, 32 independent orders used cyclically and all fresh orders were $.01066$, $.003932$, $.000991$ and $.000736$. With only 32 local entries the mean was $.003599$. Moving the starting point can help at finite size. It leaves all cuts in one circular interval system. The bound in Section~\ref{sec:bank} concerns the asymptotic order of the worst-case error, and does not imply identical constants.

\begin{table}[htbp]
\centering
\caption{Reusing orders on continuous contrasts at $n=16k$ with $\log_2 n$ visible bits. Mean KL in units of $10^{-5}$ and one standard error over four groups of four trials. The final column stores one permutation rank per list entry at $k=128$ before amortization.}\label{tab:orders}
\small
\begin{tabular}{lrrr}
\toprule
Schedule & $k=64$ & $k=128$ & Stored bits\\
\midrule
Fixed, LP center & $807.5\pm41.5$ & $858.9\pm56.1$ & 0\\
All rotations & $239.2\pm32.3$ & $218.4\pm25.0$ & 0\\
8 global & $167.1\pm28.6$ & $137.4\pm12.0$ & 5,736\\
32 global & $34.94\pm5.90$ & $29.66\pm3.27$ & 22,944\\
128 global & $16.55\pm2.19$ & $12.06\pm1.27$ & 91,776\\
128 local & $35.20\pm4.93$ & $49.07\pm.30$ & 15,104\\
All fresh & $9.86\pm.95$ & $5.32\pm.21$ & 1,468,416\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:orders} isolates the effect of schedule on one fitting rule. The fixed-order center is weak. The specialized midpoint in Table~\ref{tab:vector} attained $197.4$ in the same units on a separate set of continuous trials at $k=128$. The rotation result gives little reason to choose it over that baseline. At this size, 32 global entries used $1/64$ of the naive storage of the full list and incurred $5.6$ times its mean loss. The local designs needed more entries to attain comparable accuracy. Storage here counts generated entries, including any repetition. It excludes uniform bits and assumes fixed algorithms for identity and rotation.

\subsection{One pass with no stored constraints}
Table~\ref{tab:onepass} compares the one-pass learner of Section~\ref{sec:online} to the fixed-order cumulative midpoint on continuous contrasts. All 144 paired comparisons across three dimensions, three horizons, two precisions and eight trials favored the fresh learner. Comparisons within trials share data. At $k=1024$ and $n=65536$ the loss ratios were $42.0$ with full uniforms and $35.9$ with 16 visible bits. This comparison changes both the order and the decoder. Precision alone does not price the design. At that size the median time in the full-precision C++ updates was $0.073$ seconds, whereas NumPy generation of shared uniforms and permutations took $1.78$ seconds. The former excludes rank lookup, sampling and final projection. Median wall time of the combined simulation was $2.35$ seconds. These are implementation-specific CPU times.

\begin{table}[htbp]
\centering
\caption{Mean forward KL in units of $10^{-6}$ at $n=64k$. Uncertainty is one standard error over eight trials. Finite means $\log_2 n$ uniform bits.}\label{tab:onepass}
\small
\begin{tabular}{rrrrr}
\toprule
& \multicolumn{2}{c}{Full uniforms} & \multicolumn{2}{c}{Finite uniforms}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$k$ & Fixed midpoint & Fresh online & Fixed midpoint & Fresh online\\
\midrule
128 & $142.5\pm9.1$ & $19.14\pm.99$ & $152.1\pm11.4$ & $24.25\pm1.11$\\
512 & $126.1\pm5.7$ & $6.43\pm.16$ & $136.4\pm4.9$ & $8.14\pm.21$\\
1024 & $129.9\pm3.2$ & $3.10\pm.06$ & $140.8\pm3.3$ & $3.92\pm.07$\\
\bottomrule
\end{tabular}
\end{table}

For the conditional model at $k=32$, $d=4$ and $n=1024$, the same online rule with ten visible bits gave mean test KL $.003788$ in fixed order and $.001463$ with fresh orders. The fresh batch LP remained better at $.000736$. At longer horizons a stronger fixed-order control projected the coefficients of each cumulative function separately on every draw, then differenced and projected the predictions. With $n=128kd$ and $\log_2 n$ visible bits, this control gave $.0001542$ versus $.00001936$ for fresh online at $k=32$, and $.0001741$ versus $.00000577$ at $k=128$. At the latter setting the direct scalar message using only the token ID bit budget gave $2.0\times10^{-8}$. These are means over twelve trials. The direct comparison rules out a practical claim of more efficient parameter communication on this test.

\section{Connections and boundaries}
\smallhead{The sampling operations already exist.}
Kuditipudi et al.\ \cite{kuditipudi} and Li et al.\ \cite{li} use a random permutation and a uniform with an inverse transform draw. Their inferential problem is detection. We use repeated visible draws or a realizable linear prediction model to estimate probability vectors. The sampling construction is shared. Draxler et al.\ \cite{ptp} and Tang et al.\ \cite{kforce} use uniform inputs for parallel predictions, and Zhang et al.\ \cite{gd} use teacher Gumbel noise in training a generator. Our fitted predictor uses no noise as an input at test time. PA-Tree \cite{patree} learns cumulative boundaries with direct sparse probability supervision for speculative decoding. These works rule out novelty for the general idea of retaining teacher noise.

\smallhead{Geometric inversion.}
In Dempster--Shafer multinomial inference, probability intervals and the choice of order have a long history \cite{lawrence}. Jacob et al.\ \cite{jacob} give the Gumbel-related simplex construction, ratio constraints and shortest paths. Their latent random sets supply direct geometric precedents. Revealed preference work \cite{zhang} also gives difference constraints. Subtracting two perturbed winners with the same noise already appears in implicit maximum likelihood estimation \cite{imle}. We make no novelty claim for that gradient or loss. Our Gumbel result bounds the worst feasible average log-ratio spread under the actual dependent race constraints.

\smallhead{Learning with random inequalities.}
The rate of out-of-sample violation used here is in the spirit of convex scenario optimization \cite{campi} and stable compression \cite{helly,stable}. Consistent recovery from dithered quantized projections \cite{jacques} also uses a cell of linear inequalities. Here each normal is induced by a random prefix ending at a teacher-selected rank, rather than an independently specified projection. The prefix discrepancy bound, the circular order budget, the directed Gumbel comparison and the conditional prediction rates are the specific mathematical claims at issue.

\smallhead{Coupling and objectives.}
A recent note \cite{replay} uses the same union of boundary intervals to bound worst-case disagreement between two specified laws at fixed total variation. Our upper bound needs a lower estimate in every error direction for an unknown law. Coupling results \cite{angel,daliri,lorberbom} often seek high agreement. In our problem one wants sufficiently many alternative parameters to be ruled out by a fresh uniform. This can reverse a coupling preference. The comparison is possible even though any deterministic change of names applied to the entire experiment would leave its difficulty unchanged. One has to change the sampling order \emph{across} observations, or exploit a particular known structure as in Section~\ref{sec:example}.

\section{What changes when the observation rule changes?}\label{sec:extensions}
The comparison between one order and many keeps the tape format and inverse transform fixed. We vary those assumptions individually below. The supplement \emph{What can a recorded random draw teach?} gives the detailed proofs for preassigned observations.

\subsection{Common prefix length and the boundary at one sample per category}
Write $M=2^b$ for the number of cells retained per uniform. The data include the label, its order and $\lfloor MU\rfloor$ in each row. Let $R$ denote the least worst-case expected forward KL over preassigned designs and estimators, averaging over the design randomization as well. For fixed $0<a<1<A$ in the envelope and $k\to\infty$, the two conditions for $R\to0$ are
\[
 (1-n/k)_+\to0,\qquad
 \max\{n/k,nM/k^{3/2}\}\to\infty .
\]
The first concerns the number of independent observations even with the whole tape. The second explains why at $n/k\to1$ a grid of order $\sqrt k$ cells can still fail. At exactly $n=k$ the consistency statement leaves the exact risk rate unresolved.

For each fixed $\epsilon>0$ and $n\ge(1+\epsilon)k$, put $K=\min(k,M)$. Estimate (P1) in the supplement gives
\[
 R\asymp_{\epsilon,a,A}
 \min\left\{\frac{k}{n},
   \max\left\{\frac{k^3}{K^2n^2},\frac{k}{Mn}\right\}\right\}.
\]
Thus one bit gives order $k/n$ throughout this regime. For $M\ge k$, the two inner terms cross at $n=M$. As $n/k\to\infty$ attaining order $k/n^2$ with a common raw prefix requires $M\gtrsim n$, which also suffices. The upper bound uses independent uniform orders. Summing costs for separately observed rows cannot price a joint code for the whole tape. A teacher free to report a numerical estimate has another channel.

\subsection{Parameter-dependent rotations}
Preserving the marginal law leaves considerable freedom. In a binary experiment write $Y_t=1$ if $U_t$ lies in the circular interval starting at $2^t\theta$ of length $\theta$. This is a Bernoulli draw of mean $\theta$. A large boundary derivative alone does not prove exponential accuracy.

\begin{proposition}
For this doubling rule, even with all uniforms visible, the worst-case expected forward KL over $1/4\le\theta\le3/4$ is at least $c/n^2$.
\end{proposition}
\begin{proof}
Take $\theta=1/4$ and $\theta'=\theta+\delta$, where $\delta=2^{-s}$ and $s=\lceil\log_2(8n)\rceil$. Couple by the same uniforms. At $t\ge s$ the intervals have identical starts modulo one and disagree with probability $\delta$. For $0\le t<s$ their disagreement probability $d_t$ is at most both $1/2+\delta$ (sum of lengths) and $2^{t+1}\delta+\delta$ (translation and extension). Consequently $\max_t d_t\le5/8$ and $\sum_t d_t\le 2+2n\delta$ for either starting index zero or one. Independence gives an absolute positive lower bound on $\prod_t(1-d_t)$, since $\log(1-d)\ge-8d/3$ on this interval. On the coincident transcripts any estimate is at distance at least $\delta/2$ from one of the two parameters. The sum of the two expected losses is therefore at least a constant times $\delta^2$ by Pinsker's inequality, and $\delta\ge1/(16n)$.
\end{proof}
Other rotations behave differently. Partition the circle into at most $C_0 k$ labelled arcs with predetermined labels and real endpoint lifts that are $H$-Lipschitz in $\ell_1$, $H\ge2$. Keep exact sampling marginals and full uniforms. In the range $n\ge C k(1+\log H/\log k)$ the best risk is of order $k/(n^2H^2)$. The supplement proves the lower bound by controlling information from all translates of each endpoint. Its upper bound rotates a fixed order by $(H/2)W^\top p$ modulo one with fresh public independent uniform entries of $W$ on $[-1,1]$. This changes the simulator and lies outside the comparison among preassigned label orders.

\subsection{How many public bits specify an order?}
For prime $k$, an affine order $ai+b$ sends the frequency $r$ of a normalized real Fourier mode to $s=ar\bmod k$. A geometric sum bounds each absolute prefix by $C\sqrt k/\min(s,k-s)$. Averaging the clipped bound over nonzero $r$ gives $O((\log k)/\sqrt k)$ even for a mixture of these orders. Some direction therefore defeats the uniform prefix criterion. Binary affine orders have a corresponding Walsh obstruction. This leaves open what a different estimator could recover.

A short randomized description does suffice. Take the least power of two $q\ge k$ and evaluate a uniformly random polynomial of degree at most three on $k$ distinct field elements in $\mathbb F_q$. Sort the keys with ties broken by label. This uses $4\log_2 q$ public bits per order. Four-wise independence supplies the second and fourth moments for the clipped prefix test. Passing from a random key threshold to a random rank requires controlling empty runs of keys, as proved in the supplement. The resulting existence proof for a list of $O(k)$ seeds leaves the efficient deterministic selection problem.

\subsection{A nonuniform teacher and an unsuccessful grouping rule}
Let $s_j$ be the fitted cumulative probability minus the true one at internal cut $j$. On a leftward move retain at most half of the true mass to its left. On a rightward move retain at most half to its right. The retained intervals are disjoint up to endpoints, and every retained point changes the rank returned by the inverse transform. Thus disagreement is at least
\[
 \sum_{j=1}^{k-1}\min\left\{|s_j|,
 \tfrac12 p_{\pi_j}\ind_{\{s_j<0\}}+
 \tfrac12 p_{\pi_{j+1}}\ind_{\{s_j>0\}}\right\}.
\]
For known consecutive groups $B$ with $c s_B\le p_i\le C s_B$ for $i\in B$ and $ns_B\ge C'$ throughout, the within-group construction in the supplement attains expected loss at most $C''n^{-2}\sum_B s_B^{-1}$ with cells of width at most $1/n$. Grouping by a public reference does not ensure these hypotheses.

We reran the original 384-state example with dyadic groups defined by the public reference. A common uniform, jitter, split and solver within each paired trial isolate the schedule change. Table~\ref{tab:dyadic} compares changing order globally with changing order only inside the groups.
\begin{table}[ht]
\centering\small
\caption{Changing orders on the same text states. KL weights states equally. Calibrated loss counts bits per byte on the full test set. Positive differences favor the global order. Errors are paired standard errors over five seeds on fixed documents.}\label{tab:dyadic}
\begin{tabular}{llrrr}
\toprule
Draws & Quantity & Global & Grouped & Paired difference\\
\midrule
64 & KL & .025857 & .029426 & $.003569\pm.000861$\\
   & Bits per byte & 3.275233 & 3.277074 & $.001841\pm.000795$\\
128 & KL & .011683 & .012961 & $.001277\pm.000275$\\
    & Bits per byte & 3.270201 & 3.270993 & $.000792\pm.000208$\\
\bottomrule
\end{tabular}
\end{table}
The grouped schedule lost on both measures in all five paired seeds at both budgets. In 387 of 1,398 nonsingleton groups, teacher probabilities differed by more than a factor of two. At 128 draws, 1,156 such groups contained a token with expected count below one. The result concerns this public grouping with the same global solver. It leaves adaptive grouping and alternative estimators open.

\subsection{Moving from linear probabilities to softmax}
The cumulative probabilities of a softmax model need not be affine in its parameters. A convex fit to tangents at a pilot estimate therefore incurs a remainder as well as the cell error. In a paired experiment we used a first third of the data to compute the pilot and the remainder for an affine correction. Infeasible hard constraints were retained by minimizing hinge slack. The full-sample fit linearized once at zero had 21 infeasible systems out of 96, while the two-stage fresh-order fits had none at the last step.

This improvement in feasibility need not improve prediction. At eight classes and teacher scale $.6$, the two-stage fresh fit lost to both the uniform and regularized label-only predictors on all eight seeds at 256 samples. At 16,384 samples its mean integrated KL was $.672$ in units of $10^{-6}$ nats against $1.13$ for separate fixed cuts and $.236$ for a single fresh stage. Only five of eight seeds favored two fresh stages over separate fixed cuts. The data cost of a pilot can dominate the curvature correction. The supplementary study preserves all trials and the precise parameterization. Neither this test nor the preceding one estimates the cost of training a language model. All inference here assumes access to the specified random tape and labels under the stated sampling experiment.

\section{Conclusion}
The conditional law of a sampled label given its random tape is a design choice. For a balanced categorical teacher, changing only the cumulative order makes a dimension-dependent difference to how well a learner can estimate probabilities. The gain survives finite precision, a deterministic existence argument and a linear conditional model. Its practical value is constrained. An unrestricted teacher can always transmit the same transcript or send a more useful message. A teacher required to return reusable independent samples is a different case.

The theory leaves open how to certify a good short order list efficiently, how to remove the dependence of constants on the probability floor, and whether the one-pass learner can tolerate model misspecification. The small text experiment is a reason to demand those tests. It shows a measurable effect under equal draw counts but a loss to elementary alternatives under equal communication.

\smallhead{Reproducibility.}
The accompanying package includes source, full trial tables, CPU solvers, the numerical aggregates needed to replay the text test, document provenance and a separate audit of closest precedents. The proofs use exact arithmetic. Midpoint, center and count-anchored fits in the experiments are explicitly distinguished from the minimum-norm estimator used for the upper bounds.


\begin{thebibliography}{99}
\bibitem{matousek} J. Matou\v{s}ek. The determinant bound for discrepancy is almost tight. \arx{1101.0767}.
\end{thebibliography}
\end{document}